\documentclass[10pt,a4paper,leqno]{amsart}
\usepackage{amsmath,amssymb}
\usepackage[textwidth=160mm,textheight=249mm,centering]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{thm}{Theorem}

\newcommand\Z{\mathbb Z}

\theoremstyle{definition}

\allowdisplaybreaks

\usepackage{mathtools,microtype}

\newcommand{\arc}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\zd}[1]{\href{https://doi.org/10.5281/zenodo.#1}{doi:10.5281/zenodo.#1}}
\title[Ranked verifier accuracy from noisy reports]{Sharp simultaneous bounds for ranked verifier accuracy from noisy finite-pool reports}
\author{Eren Ercan}
\thanks{\href{mailto:eren321@gmail.com}{\texttt{eren321@gmail.com}}}
\date{2 January 2027}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Sharp simultaneous bounds for ranked verifier accuracy from noisy finite-pool reports},pdfkeywords={best-of-k selection, verifier accuracy, partial identification, finite population, total positivity, audit design}}
\begin{document}
\begin{abstract}
Given incomplete reports of the correctness of a ranked selection, we recover simultaneous sharp bounds at unreported sample sizes. Two linear programs suffice across any number of point reports between consecutive uncertain reports, with alternating endpoint directions. We give a polynomial flow formulation for joint ranked, gate, fallback and any-success reports, with an integer version for a fixed number of tasks. For a reported prefix we give a finite-task construction preserving every reported value under integrality and a margin condition. At the next budget the loss is at most half a lattice step, and this is sharp. A convex program determines the minimax allocation of additional rank audits under deterministic quadratic error budgets.
\end{abstract}
\maketitle
\section{A pair of extremal correctness profiles}
Rank a pool of $N$ candidates from low to high, resolving ties before subsampling. Choose a uniform $k$-subset without replacement and return its highest-ranked member. If $r_j$ is mean correctness at rank $j$, the accuracy is
\begin{equation}\label{eq:rank}
 A_k=w_k r,\qquad w_{kj}=\binom{j-1}{k-1}\bigg/\binom Nk,\qquad 1\le k,j\le N .
\end{equation}
These are the ranked selector weights of Rui et al.~\cite{R} in reversed rank order. There are $\binom{j-1}{k-1}$ subsets won by $j$. No independence is needed in generating a pool. Every $r\in[0,1]^N$ is realized, for instance by independent labels across ranks in the population. The ranking need not be calibrated.

Let $I$ index point reports and $D$ index positive-width interval reports, disjoint. Write $\mathcal P$ for the box of profiles cut by the reported equalities and inequalities. Feasibility is assumed. Intervals may be simultaneous confidence intervals, in which case the conclusions hold on the joint coverage event. A block is a component of $[N]\setminus D$ in integer order. For a block $B$ put $K=B\setminus I$, $\sigma_k=(-1)^{|\{i\in I:i>k\}|}$.
\begin{thm}[Two programs per block]\label{th:common}
For arbitrary strictly positive weights $a_k$, every maximizer and minimizer over $\mathcal P$ of
\[
                         \sum_{k\in K}a_k\sigma_k A_k
\]
attains the corresponding maximum or minimum of \emph{each} signed summand. Extremizers can be chosen with at most $|I|+|D|$ fractional entries. The conclusion holds with arbitrary coordinate intervals and with any totally nonnegative matrix in place of the normalized Pascal matrix, with independent point rows.
\end{thm}
In particular two programs suffice for all missing budgets with point reports, and two suffice for all budgets beyond the last interval or point report. Endpoints then apply to any nonnegative mixture of the unsigned extrapolation budgets. A point row inside a block reverses the direction. Thus, for example, if budgets 2 and 6 are known and budget 9 has an interval, the maximization below 9 seeks large $A_1,A_7,A_8$ and small $A_3,A_4,A_5$ on one common profile. In contrast, with only $N=3$ and a report $0.45\le A_2\le0.55$, maximizing $A_3$ uses $r_2=0$ and $r_3=0.825$, whereas maximizing $A_1$ uses $r_2=1$ and $r_3=0.325$. Indeed $A_2=(r_2+2r_3)/3$. No common upper profile crosses that interval. The companion implementation uses two solves for each block of missing budgets. It also tightens the reported intervals individually if their input endpoints are redundant.

The classical discrete moment program is treated by Pr\'ekopa \cite{P}. Extremal distributions in discrete convex orders are another antecedent \cite{D}. The failure-count law for finite pass@$k$ lives on a simplex. Ercan \cite[Theorem 1.1]{S15} gives simultaneous gap bounds there and parity across point reports. The present box model has a different dual certificate at the active coordinate faces. Its mixed-report form joins all gaps separated only by point data. The independent-attempt extrapolation problem in \cite{S2} also differs from \eqref{eq:rank}. For example, a pool with just the bottom rank correct has pass@$N$ equal to one and $A_N=0$.

\begin{proof}[Proof of Theorem~\ref{th:common}]
The Pascal matrix is totally nonnegative by the nonintersecting path formula \cite{GV}. Indeed paths from $(0,1-k)$ to $(j-1,0)$ with steps $(1,0),(1,1)$ have the given binomial counts and a reversed pairing forces intersection. Positive row scaling preserves this property.

First use a nondegenerate vertex maximizing the sum. Let $J$ be the free columns, $H$ the active report rows including $I$, both ordered, with $|J|=|H|$ and $\det W_{H,J}>0$. For each target expand on the free columns,
\[
 w_{k,J}=\alpha^{(k)} W_{H,J},\qquad
 d_j^{(k)}=w_{kj}-\alpha^{(k)}W_{H,j}.
\]
For $j\notin J$ the latter number is a bordered determinant divided by the basis determinant. Its weak sign is
\[
 (-1)^{|\{h\in H:h>k\}|+|\{u\in J:u>j\}|}.
\]
For $i\in H\cap D$ the coefficient $\alpha_i^{(k)}$ has weak sign $(-1)^{|\{h\in H:\min(i,k)<h<\max(i,k)\}|}$ by replacing row $i$ and sorting. After multiplying by $\sigma_k$ both signs are constant across $K$ for each fixed active constraint: only point rows can intervene. The coefficients on point equalities are unrestricted. This also covers empty bases.

For a maximum the coefficient of an upper face must be nonnegative and that of a lower face nonpositive, by the basis normal cone. Since no signed coefficients cancel, the same holds term by term, proving optimality for every signed target. Reverse for minima.

For completeness, perturb all box and interval ends outward by at most $\delta$ and allow the point values to move by $o(\delta)$. Independence of the point rows provides a fixed right inverse translating every original feasible point by $o(\delta)$ to meet the new equalities. Choose the expansions between $\delta/2$ and $\delta$ and avoid the finitely many degeneracy hyperplanes. The perturbed feasible sets are bounded and converge to the original set in Hausdorff distance by compactness and the translation just given. A subsequential limit gives a common optimizer with the stated fractional count for the unit box (in general count entries away from their endpoints). Since all weights are positive, every optimizer of the sum must attain each individual optimum.
\end{proof}

\section{Joint gate and fallback reports}
Rui et al.~\cite[Theorem 3.1]{R} recover marginal count histograms from complete any-success curves and obtain simultaneous extremal couplings under nested binary verification. A selected answer may also depend on its rank \emph{inside} a gate. We retain that dependence and admit incomplete measurements of several rules on the same pools.

Each rank carries a correctness bit $Y$ and a gate bit $G$. The gated rule takes the highest ranked passing candidate if one occurs and otherwise the highest ranked failing candidate. Let $C_k^+,C_k^-$ be the unconditional probabilities of a correct answer in the two branches and $H_k$ the probability of taking the passing branch. Let $P_k$ denote any correct answer in the subset, regardless of selection.
\begin{thm}[Joint feasibility by a flow]\label{th:flow}
All attainable vectors of $A_k,C_k^+,C_k^-,H_k,P_k$ and the joint histogram of gate, correct and correct-passing counts are the linear image of a unit flow on an acyclic graph with $O(N^5)$ edges. Interval reports, including conditional branch accuracy at positive branch probability, impose linear constraints. Every bound on a linear functional is sharp. For $T$ equally weighted tasks the attainable set is obtained by using integral flows of value $T$ and dividing observables by $T$.
\end{thm}
\begin{proof}
Branch first on the total number $m$ of passing ranks. After reading the lowest $j$ ranks record their number $g$ passing, $c$ correct and $u$ both. Append each possible pair of bits, updating counts and pruning states that cannot end at $g=m$. Use a common sink. On an edge entering level $j$ with new counts $g,c,u$ and appended bits $G,Y$, pay
\[
 Y w_{k,j},\qquad YG w_{k,N-m+g},\qquad Y(1-G)w_{k,j-g}
\]
for the first three coordinates respectively, interpreting unused terms as zero. Stable sorting into failing then passing ranks proves these weights. At the sink pay $1-\binom{N-m}k/\binom Nk$ and $1-\binom{N-c}k/\binom Nk$ for the last two coordinates, and record $(m,c,u)$. Every path realizes one labelled pool and every pool gives a path. Flow decomposition, integral for integral flows, proves both assertions. For example a conditional interval imposes $lH_k\le C_k^+\le u' H_k$ with $H_k>0$. With a declared lower bound on the denominator the feasible set is closed. With strict positivity alone compute extrema on its closure when feasible and test attainment on the optimizing face. Feasibility of simultaneous strict constraints is tested by maximizing their common slack.
\end{proof}

Uniform choice among passing candidates with uniform fallback also fits. The two branch payments at the terminal state are $H_k u/m$ and $(1-H_k)(c-u)/(N-m)$ using the path-specific $H_k$ and zero for an empty branch. A fixed number of Boolean gates can be retained simultaneously by counting the finitely many label types, including their eventual totals. Any stable ordering of the types pays its within-type rank plus the totals of lower types. This gives polynomial size for a fixed type alphabet. Additional side constraints need not preserve flow integrality.

\section{Finite-task extrema}
For ranked reports alone, $T$ equal tasks give precisely $Tr_j\in\{0,\ldots,T\}$ independently across $j$. Thus integer programming in $N$ variables suffices. Point reports can make the relaxation strictly loose. With $N=4$, $A_1=1/2$, $A_3=1/4$, a single binary pool satisfies $r_3+3r_4=1$ and forces $A_4=0$. The profile $(1,2/3,0,1/3)$ attains $A_4=1/3$ in the relaxation.

Even simultaneous attainment can fail. For one binary pool of size eight prescribe $56 A_3=25$. The minimum number correct is two, attained at ranks six and seven since $10+15=25$ and no weight equals 25. But $A_8=1$ is attainable with ranks three, four and eight since $1+3+21=25$. No two successes including rank eight suffice since four is absent among the weights. The signed upper problem would require both minima of $A_1$ and maxima of $A_8$.

\begin{thm}[Simultaneous transfer to finite pools]\label{th:grid}
For every profile there is a population of $T$ equally weighted pools with
\[
             |\widetilde A_k-A_k|\le k/(2NT)\qquad(1\le k\le N).
\]
The multiplier $1/2$ is optimal. If $\sum r_j$ is an integer, each task may be required to have precisely that many correct answers.
\end{thm}
\begin{proof}
Round every suffix sum $T\sum_{i\ge j}r_i$ to its nearest integer with ties upward. Consecutive differences lie in $[0,T]$ and give the new counts. Summation by parts bounds the error by $1/(2T)$ times $w_{k1}+\sum_{j>1}(w_{kj}-w_{k,j-1})=w_{kN}=k/N$. For the extra constraint deal the ones consecutively to tasks in cyclic order without resetting between columns. No task repeats in any column. A top-rank mean $1/(2T)$ forces the stated loss at $k=N$.
\end{proof}
For an outer bound solve the relaxed programs. For an inner bound shrink each report interval by its error on both ends and round a common optimizer when that system is feasible. For point reports an alternative finite algorithm stores reachable integer totals $\sum_{j\le i} n_j\binom{j-1}{k-1}$ for each reported $k$, $0\le n_j\le T$. At a fixed vector of totals keep only the best additive target score. Appending $n_{i+1}=0,\ldots,T$ and testing intervals at the end is exhaustive by induction, in at most $N(T+1)\prod_{k\in I\cup D}(1+T\binom Nk)$ transitions per objective. This is a pseudopolynomial bound for a fixed number of reports.

\section{Preserving an initial block of point reports}
One can do considerably better than first-order rounding when a short prefix has already been released. There is a necessary integrality test
\begin{equation}\label{eq:lattice}
                T\binom Nk A_k\in\Z,\qquad 1\le k\le m .
\end{equation}
It becomes sufficient in the following interior region. This also gives a quantitative inner approximation to all later endpoints.

\begin{thm}[Prefix-preserving transfer]\label{th:prefix}
Let $1\le m<N$, $M=m+1$, and suppose \eqref{eq:lattice} holds and
\[
                  2^{M-1}\le Tr_i\le T-2^{M-1}
                 \quad(1\le i\le N).
\]
There is a population of $T$ binary tasks preserving $A_1,\ldots,A_m$ and satisfying simultaneously
\begin{equation}\label{eq:high}
        |\widetilde A_k-A_k|\le
       \frac{\binom kM}{2T\binom NM}\qquad (M\le k\le N).
\end{equation}
The factor at $k=M$ is sharp. Alternatively a distribution on at most $N+1$ count profiles preserves the prefix on every outcome and is unbiased at every rank, with twice the displayed errors. In either construction the numbers of correct answers per task can differ by at most one. A deterministic transfer takes $O(NM)$ arithmetic operations before writing the tasks.
\end{thm}
\begin{proof}
Extend sequences by zero past $N$. Write $(Sx)_j=\sum_{i\ge j}x_i$ and $(\Delta x)_j=x_j-x_{j+1}$ for $1\le j\le N$. They are inverse. For $x_i=Tr_i$ the unnormalized report is
\[
 T\binom Nk A_k=(S^kx)_k,\qquad
 (S^kx)_j=\sum_{i\ge j}\binom{i-j+k-1}{k-1}x_i .
\]
Set $u=S^Mx$. The first $M$ coordinates of $u$ have the same fractional part. Indeed for $1\le j\le M$ the kernel extends to $1\le i<j$ with value zero. Vandermonde convolution gives
\[
 u_j=\sum_{a=0}^{M-1}\binom{M-j}{M-1-a}
                 \sum_{i=1}^N\binom{i-1}{a}x_i .
\]
All terms except possibly the last are integral, and its coefficient is one.

For $0\le\theta<1$ put $U_j=\lfloor u_j+\theta\rfloor$, $e=U-u$ and $n=\Delta^M U$. The error $e$ is constant on the first $M$ positions. Every coordinate, including the zero extension, belongs to $[\theta-1,\theta]$. The positive and negative parts of the alternating binomial stencil each sum in magnitude to $2^{M-1}$, so $|n_i-x_i|\le2^{M-1}$. Thus $0\le n_i\le T$. For $k<M$ the report error before normalization is $(\Delta^{M-k}e)_k=0$. For $k\ge M$ it is $(S^{k-M}e)_k$, with nonnegative coefficients summing to $\binom{N-M}{k-M}$, including $k=M$. Divide by $T\binom Nk$ and choose $\theta=1/2$. A common uniform shift instead gives mean-zero error and at most $N$ breakpoints. The cyclic dealing in Theorem~\ref{th:grid} gives the task count assertion.

For sharpness take $T$ even and large. Start all $x_i$ at $T/2$ and add
$\frac12(-1)^{m-i}\binom mi$ at ranks $i+1$, $0\le i\le m$. The order-$m$ difference of $\binom ia$ vanishes for $a<m$ and equals one for $a=m$. Thus the prefix is integral and the next unnormalized report is half-integral. Every integer realization incurs at least the claimed error.
\end{proof}

The finite difference mechanism is related to higher-order sigma--delta quantization \cite{DD}. Here the integration direction and the equal boundary errors are imposed by the binomial reports. The interior condition is sufficient and can be tested by linear programming. For example, take a simultaneous fractional endpoint $r$ and another feasible profile $r^0$ with $T\min_i\{r_i^0,1-r_i^0\}\ge a\ge2^{M-1}$. Mixing in a proportion $2^{M-1}/a$ of $r^0$ enforces the margin. For prefix-only data this bounds every endpoint loss by that proportion plus \eqref{eq:high}. For additional interval data require the mixture to fit the intervals contracted by \eqref{eq:high}. Outside the margin one can still test the integer counts directly at every shift breakpoint. The prefix identities are unconditional under \eqref{eq:lattice}.

\section{Buying additional precision}
Consider calibrated rank audits $z_j$ of precisions $q_j\ge0$ subject to the deterministic joint bound $\sum q_j(z_j-r_j)^2\le1$. Zero precision omits that rank. The design cost is $c^\top q$, $c>0$. This model also describes repeated observations with additive squared-error energy and the corresponding precision-weighted averages. Let $w$ range over any finite set of linear targets, with requested absolute errors $\rho_w>0$, and set $\mathcal D=(\mathcal P-\mathcal P)/2$.
\begin{thm}[Minimum precision design]\label{th:audit}
The least nonadaptive cost for worst-case simultaneous errors $\rho_w$ is the value of the convex program
\[
 \min_{q\ge0} c^\top q,\qquad
 \sum_j q_j d_j^2\ge1\quad
 (d\in\mathcal D,\ w d>\rho_w,\ \text{each }w).
\]
For each $w$ with $\max_{\mathcal D}w d>\rho_w$, separation reduces to minimizing a convex quadratic over the report polytope twice with the single added constraint $w(r-r')\ge2\rho_w$. When $\mathcal P$ is centrally symmetric, even sequential allocation under one total error budget has the same worst-case value.
\end{thm}
\begin{proof}
A pair $r,r'$ can share an audit transcript precisely when their half-difference has weighted squared norm at most one, by the triangle inequality and the common midpoint transcript. For each target the midpoint of the compatible range attains half its width. Therefore a violation is a $d$ with $w d>\rho_w$ and squared norm at most one. If equality holds in the norm, slight scaling toward zero preserves strict violation and reduces the norm. This proves the inequalities. If a strict violator of the target exists, the weak halfspace section is the closure of the strict section by convexity. Its minimizing quadratic gives a valid separating inequality even on the boundary by continuity.

For central symmetry run any deterministic sequential policy on the transcript that always reports the center. Its final accumulated precisions must obey the program: if they fail, the two profiles center plus and minus $d$ belong to $\mathcal P$ and both admit that entire transcript. Conversely buy the fixed optimal design. A finite optimum exists since sufficiently large uniform precision works and the feasible set is closed.
\end{proof}
For illustration, without prior reports and for one probability row $w$, equal prices and $0<\rho<1/2$, take $q_j=w_j/\rho^2$. Cauchy--Schwarz proves feasibility and the constant direction $d_j\downarrow\rho$ forces total precision at least $\rho^{-2}$. Thus this design is optimal including against adaptive allocations. The separation program handles multiple budgets and informative prior intervals without assuming that this proportional rule continues to work.

Rui et al.~\cite[Proposition 4.3 and Appendix C]{R} optimize stochastic rank acquisition, including a harmonic full-curve factor and asymptotic gold-label complexity. Guan and Deng \cite[Proposition 1 and Theorems 2, 5]{G} analyze endpoint coverage, unbiased pass@$k$ and rare successes. Sun \cite{U} studies paid exchangeable batches and checkpoint choices. Theorem~\ref{th:audit} prices a deterministic error set. To apply it statistically one first needs a valid joint error region for the chosen observation process.

\end{document}